\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Harmonic digit sums: Gaussian edge and threshold},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11B75, 11D68, 11N37, 60F05},
  pdfkeywords={Egyptian fractions, harmonic sums, local admissibility, central limit theorem}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{classes}{24}{%
  \ifstrequal{#1}{image}{52}{%
  \textbf{[MISSING VAL: #1]}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{classes}{twenty-four}{%
  \ifstrequal{#1}{image}{fifty-two}{%
  \textbf{[MISSING WORD: #1]}}}%
}

\title[Harmonic digit sums: Gaussian edge and threshold]{Harmonic digit sums: Gaussian edge and threshold}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 30, 2026}
\subjclass[2020]{11B75, 11D68, 11N37, 60F05}
\keywords{Egyptian fractions, harmonic sums, local admissibility, central limit theorem}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $8$ of $8$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/harmonic-digit-sums-gaussian-edge-and-threshold}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Fix an integer $r\ge1$. Which points allowed by the prime congruences occur as $\sum_{k=1}^n a_k/k$ with integer digits $0\le a_k\le r$? Write $H_n=\sum_{k=1}^n1/k$, $\ell=\log n$ and $u=\log\ell$. For fixed $c>0$, every allowed point of $[cu^2/\ell,rH_n-cu^2/\ell]$ occurs for all large $n$ exactly when $c>r/2$. We identify a Gaussian transition in the fraction of distinct allowed points attained in shrinking intervals and a correction to the total count. The proof uses Chen's short modular cover and extends the binary interior result of Deliev and collaborators. Translation gives the signed case. Companion page and archive: \url{https://mathdiscoveries.org/results/harmonic-digit-sums-gaussian-edge-and-threshold}.
\end{abstract}

\maketitle

\section{Which rational points occur?}
The equality $1/2=1/3+1/6$ illustrates a difficulty with counting harmonic sums. Two different digit strings can give the same rational point. We count that point once. For example at $n=6$ the binary strings give $\val{image}$ values with $\val{classes}$ different fractional parts. These numbers follow by starting with the integer zero and adjoining a translate of the current set by $L_n/k$ at each step $k$, then reducing the resulting set modulo $L_n$ for the second count.

Let $r\ge1$ be a fixed integer. Write $H_n=\sum_{k=1}^n1/k$ and $L_n=\operatorname{lcm}(1,\ldots,n)$. Our set is
\[
 V_r(n)=\left\{\sum_{k=1}^n a_k/k:
 a_k\in\{0,\ldots,r\}\right\}.
\]
For each prime $p\le n$ let $Q_p$ be its largest power at most $n$, and $m_p=\lfloor n/Q_p\rfloor<p$. Reduction modulo $p$ maps $V_r(m_p)$ to a set $S_p$ in the prime field. Call $x=b/L_n$, $b\in\mathbb Z$, admissible if for every such prime
\[
 s_p(x)=b(L_n/Q_p)^{-1}\bmod p\in S_p.
\]
The inverse exists because $Q_p$ contains the full power of $p$ dividing $L_n$. Multiplying a representation by $Q_p$ and reducing leaves exactly the terms indexed by $Q_p j$, so this test is necessary.

Put $R=\prod_{p\le n}p$ and $\delta=R/L_n$. Each admissible tuple of residues gives one arithmetic progression of spacing $\delta$ by the Chinese remainder theorem. Thus the number of admissible points in $[0,1)$ is
\[
 K=\delta^{-1}\prod_{p\le n}|S_p|.
\]
For $s\in S_p$ let $d_p(s)$ be the least real value in $V_r(m_p)$ reducing to $s$. Let $U_p$ be independent and uniform on the respective $S_p$. Define
\[
 X=\sum_{\sqrt n<p\le n}\frac{d_p(U_p)}p,
\]
\[
 \mu=\mathbb E X,\quad \sigma^2=\operatorname{Var}X,\quad W=\max X.
\]
We take $\sigma\ge0$. A tuple fixes a minimum expenditure on each large prime block. For admissible targets in the lower half of the range, a slack of $o(\sigma)$ above this minimum total suffices for completion.

\section{The edge and the count}
Write $\ell=\log n$, $u=\log\ell$ and
\[
 E=(u^2/2+u\log u)/\ell,\qquad B=u\log\log u/\ell.
\]
All logarithms are natural. Limits are as $n\to\infty$. Let $\Phi$ denote the standard normal distribution function.

\begin{theorem}[Cost of a residue tuple]\label{thm:cost}
For fixed integral $r\ge1$,
\[
 \mu=(r/2)E+O_r(B).
\]
\end{theorem}
\begin{theorem}[Largest cost]\label{thm:max}
For fixed integral $r\ge1$, $W=rE+O_r(B)$.
\end{theorem}
\begin{theorem}[Spread]\label{thm:spread}
For fixed integral $r\ge1$,
\[
 \sigma=n^{-1/2}u^{3/2+o(1)}.
\]
\end{theorem}

\begin{theorem}[Local density]\label{thm:edge}
For fixed integral $r\ge1$ there exist widths $h_n$ with $h_n/\sigma\to0$ and $h_n/\delta\to\infty$. For every such sequence and every fixed real $z$, let $I_n$ be any interval of width $h_n$ centred at $\mu+z\sigma$, with either endpoint independently included or excluded. For all large $n$, $I_n$ contains at least one and only finitely many admissible points, and the fraction of these lying in $V_r(n)$ tends to $\Phi(z)$.
\end{theorem}

\begin{theorem}[Coverage]\label{thm:threshold}
Fix an integer $r\ge1$ and a real $c>0$. Every admissible point of
$[cu^2/\ell,rH_n-cu^2/\ell]$ belongs to $V_r(n)$ for all sufficiently large $n$ if and only if $c>r/2$.
\end{theorem}

\begin{theorem}[Distinct values]\label{thm:count}
For fixed integral $r\ge1$,
\[
 |V_r(n)|/K=rH_n-2\mu+O_r(u^{5/4}/\sqrt n).
\]
\end{theorem}

\begin{corollary}[Signed sums]\label{cor:signed}
For every $n\ge0$ the sumset with digits $-1,0,1$ equals $V_2(n)-H_n$, using empty sums at zero.
\end{corollary}
\begin{corollary}[Translation of the edge]\label{cor:transfer}
Call a rational $y$, a signed sum or not, admissible if $y+H_n$ is admissible for $r=2$. With all parameters taken at $r=2$, Theorem~\ref{thm:edge} holds with centre $\mu+z\sigma-H_n$ and the same width conditions. For fixed $c>0$ eventual coverage of admissible points in $[cu^2/\ell-H_n,H_n-cu^2/\ell]$ holds exactly for $c>1$. The signed cardinality divided by $K$ is $2H_n-2\mu+O(u^{5/4}/\sqrt n)$.
\end{corollary}

\subsection{Prior work}
Binary image size has a long history~\cite{BE,BGM,BGMS}. Kominers and Neu separate large prime coordinates and bound collisions in the binary image~\cite{KN}. For binary digits, Deliev and collaborators~\cite{DD} give the exact fractional classes, the criterion a fixed positive distance from the ends, and $H_n+o(1)$ for the normalized count. Their quantitative interior argument reaches a sufficiently large constant times $u^2/\ell$, with a counting error of this order. We determine the strict cutoff, resolve the density within the transition and subtract the mean losses at both ends for every fixed $r$.

For positive integer targets and binary digits, Croot bounded the initial run of attainable integers~\cite{Croot}. Chen studied disjoint packings under a common denominator restriction~\cite{Pack}. His grid theorem~\cite{Grid} gives attainability of positive integers $m$ when $H_n-m\ge E+CB$ and impossibility when $H_n-m<E-CB$ for large $n$ and some absolute $C$. The two leading terms of that margin are therefore known. The loss for the particular residues of the full blocks in~\cite{Entropy} bounds $W$ from below for $r=1$. Prime-square precision for integer extrema is studied in~\cite{Square}. Gaussian laws for independent labels or projections conditioned on modular labels~\cite{Labels,Peak} weight configurations. Here one samples admissible rational points. The signed minimum studied in~\cite{DS} concerns the centre of the signed range. Our edge estimates do not settle Erdős problem 317. Yang~\cite{Yang} studies changes of reduced denominators for a fixed sequence of signs without zero digits.

\section{Completing a prescribed tuple}
First, we separate the terms whose digits are forced to meet a congruence at a large prime and minimize their total cost. Second, we show how to spend almost all of the remaining mass without changing any of these residues. The error in this second step must be smaller than the standard deviation if the completion argument is to resolve the edge.

Write $D(x)$ for $X$ evaluated at $s_p(x)$ and set $A=rH_n$. For $p>\sqrt n$ the blocks $p[1,m_p]$ of integer multiples are disjoint. Every representation therefore costs at least $D(x)$. Complementing the digits reflects the support about $A/2$ and sends each local residue $s$ to $rH_{m_p}-s$ modulo $p$. This also permutes the admissible classes.

We use the short modular cover of Chen~\cite{Grid}, Theorem 1.3. For all sufficiently large primes every residue is a sum of distinct reciprocals with denominators at most
$C\log p\log\log p(\log\log\log p)^{12}$ and real weight in $[1/4,1/2]$. Hence for all odd primes $p\le n$ we may choose integers
\[
 F_p<p,\qquad F_p\le F=C_0\ell u(\log u)^{12}
\]
so every residue occurs with weight at most one on $[1,F_p]$. Enlarge $C_0$ for small primes, using singletons and the empty set.

\paragraph{Uniform completion.}
For large $n$ one may take $\eta=C_r u(\log u)^{12}/\sqrt n$ so that every admissible $x$ with $D(x)+\eta\le x\le A/2$ is attained.
\begin{proof}
Choose minimizing digits on the large blocks. The remaining denominator divides $L_n$ and has no prime factor exceeding $\sqrt n$, by cancellation at those primes. Reserve every power of two including one. For each odd prime power $q=p^a\le n$ with $p\le\sqrt n$, allocate a separate set as follows.

If $qF_p\le n$, take $qT b$ for $1\le b\le F_p$, where $T$ is the largest power of two at most $n/(qF_p)$. Otherwise $q=Q_p$, since $q<Q_p$ would give $qp\le n$. Allocate all $Q_p j$ with $1\le j\le m_p$ in this exceptional case. Each allocated integer has $q$ as its largest odd prime power divisor. Indeed $p$ divides neither $T$ nor the multiplier, which is $b\le F_p<p$ or $j\le m_p<p$, so the exact power of $p$ in the integer is $q$. Every power of another odd prime that divides the integer divides the multiplier, and so is less than $p$. This proves disjointness and keeps all large blocks untouched.

We record the prime estimates used below. The prime number theorem gives $\pi(t)\ll t/\log t$ and $\pi(2t)-\pi(t)\gg t/\log t$. Dyadic summation gives $\sum_{p>t}p^{-2}\ll1/(t\log t)$. For $1<Y\le\sqrt n$ and $v=\log Y$,
\begin{align*}
 \sum_{n/Y<p\le n}\frac{H_{\lfloor n/p\rfloor}}p
 &=\int_0^v\frac{t\,dt}{\ell-t}+O((v+1)/\ell).
\end{align*}
Indeed, replacing the harmonic number by $\log(n/p)$ costs $O(\sum 1/p)=O((v+1)/\ell)$ by partial summation. Integrate $\ell/\log t-1$ against the Mertens estimate $\sum_{p\le t}(\log p)/p=\log t+O(1)$. The monotone weight has variation at most $2v/\ell$, giving the stated error.

The large blocks have weight $(\log 2-1/2)\ell+O(1)$ by taking $Y=\sqrt n$. There are $O(\sqrt n/\ell)$ allocated sets since exponents one and two give at most $2\pi(\sqrt n)$ and higher powers give $O(n^{1/3}\ell)$. Each has weight at most $2FH_{\lfloor F\rfloor}/n$, using $1/(qT)<2F_p/n$ or $Q_p>n/F$. Their total tends to zero. The powers of two have weight below two. Thus the unallocated integers have weight at least $H_n/2$ eventually. Spend their reciprocals, each up to $r$ times, until the residual is at most one. Each step costs at most $1/3$, so the residual lies in $[\eta,1]$.

Process the allocated sets in decreasing order of $q$. If $\rho$ is the residual, $q\rho$ is integral at $p$ because all higher levels have been cleared. For an ordinary set choose a cover with residue $Tq\rho$ modulo $p$. Dividing its weight by $qT$ clears this level at cost at most $2F/n$. For an exceptional set no previously used denominator was a multiple of $Q_p$. Every earlier subtraction therefore vanishes modulo $p$ after multiplication by $q$. Thus $q\rho$ reduces to $s_p(x)$ and admissibility supplies the digits at cost at most $rH_{m_p}/Q_p$. In both cases the new residual $\rho'$ satisfies $q\rho'\equiv0\pmod p$. Thus the largest power of $p$ dividing its reduced denominator is at most $q/p$, even if it was smaller before the step. Every other odd prime power in that denominator is below $q$, since it divides the previous denominator or an index just used.

The ordinary cost is $O(F/(\sqrt n\ell))$. For exceptional squares use $p>\sqrt{n/F}$ and the prime square tail. Higher exceptional powers have base at most $n^{1/3}$. Together these cost
\[
 \ll_r(1+\log F)\left(
 \frac{\sqrt F}{\sqrt n\ell}+Fn^{-2/3}\right)
 =o(F/(\sqrt n\ell)).
\]
Choose $C_r$ to absorb both costs. The remainder lies in $[0,1]$ with denominator dividing $Q_2$, so its finite binary expansion finishes the representation, using the index one for equality to one.
\end{proof}

\paragraph{Smaller primes.}
In fact the blocks $Q_p[1,m_p]$ for all primes are disjoint. An overlap for $p\ne p'$ would force $p'\le m_p<p$ and $p\le m_{p'}<p'$. Thus a necessary bound is
\[
 x\ge D(x)+\sum_{p\le\sqrt n}d_p(s_p(x))/Q_p.
\]
The extra sum is $O_r(\eta)$ uniformly. The exceptional powers have already been estimated. For an ordinary top power dilate a cover by $\lfloor m_p/F_p\rfloor$, as below, to pay at most $4F/n$ per prime. The prime two costs at most $1/Q_2$ using a single digit. This refinement can matter at finite heights. We keep the original $X$ throughout.

\section{Location and fluctuations}
For $\sqrt n<p\le n/F$ take $T=\lfloor m_p/F_p\rfloor$. A cover of $Ts$ dilated by $T$ gives
$d_p(s)/p\le1/(Tp)\le4F/n$. These primes cost $O(1/\ell)$ altogether. Above $n/F$ use the upper bound $rH_{m_p}$ on $d_p$ and half this on its mean by reflection. For $Y=F$ the integral in Section~3 equals $(\log F)^2/(2\ell)+O(u^3/\ell^2)$. Replacing the prime sum by this integral costs $O(u/\ell)$, which is absorbed by $O(B)$. Since $\log F=u+\log u+O(\log\log u)$, this proves the required upper bounds for $W$ and $\mu$.

For the reverse inequalities set $Z=\lfloor\ell u/(\log u)^2\rfloor$. We use the collision argument of~\cite{KN,Renyi}. For fixed $r$,
\[
 \log|V_r(Z)|\ll_r Z\log\log Z/\log Z.
\]
Indeed put $y=Z/\log Z$. Terms with denominator dividing $L_{\lfloor y\rfloor}$ give at most $1+rH_Z L_{\lfloor y\rfloor}$ values, whose logarithm is $O_r(y)$ by the prime number theorem. The remaining indices number at most $Z\sum_{y<p^a\le Z}p^{-a}$. The primes contribute $O(Z\log\log Z/\log Z)$ by partial summation, and the higher powers contribute $O(Z/\sqrt y)$ by summing the geometric tails separately below and above $\sqrt y$ in the base. Each index has $r+1$ choices.

A collision between distinct values modulo $p>n/Z$ makes $p$ divide a nonzero integer $L_Z(v-w)$ for $v,w\in V_r(Z)$. Its logarithmic absolute value is $O_r(Z)$. Each pair thus loses $O_r(Z/\ell)$ primes. The support bound gives $n^{o(1)}$ exceptional primes altogether, with total weight at most $rH_Z(Z/n)n^{o(1)}=o(1/\ell)$. Elsewhere reduction is injective, so $d_p(U_p)$ is uniform on $V_r(m_p)$ with mean $rH_{m_p}/2$ and maximum $rH_{m_p}$. All maxima can be realized together. The prime integral with $Y=Z$ and $\log Z=u+\log u+O(\log\log u)$ now gives the matching lower bounds.

The uniform distribution on $V_r(m)$ has variance $\gg_r H_m^2$ for large $m$. Indeed each admissible class contributes at most $rH_m/\delta_m+1$ points, where $\delta_m$ is its spacing at height $m$. In the first quarter of the range at least
$(rH_m/4-W_m-\eta_m)/\delta_m-1$ points per class are attained by uniform completion. Here $W_m=o(1)$ by the upper bound already proved and $\delta_m\le4/m$ since $L_m/R_m$ contains $Q_2/2$. Reflection gives the same count in the last quarter. A positive fraction thus stays at distance at least $rH_m/4$ from the mean.

There are $\gg n/(Z\ell)$ injective primes in $(n/Z,2n/Z]$. Their blocks have $H_{m_p}\asymp u$, giving the lower estimate below. For the upper estimate use $4F/n$ up to $n/F$ and the prime square tail above it. Independence gives
\[
 \frac{u^2Z}{n\ell}\ll_r \sigma^2
 \ll_r \frac{F}{n\ell}+\frac{u^2 F}{n\ell}.
\]
Equivalently,
\[
 \frac{u^{3/2}}{\log u}\ll_r \sigma\sqrt n
 \ll_r u^{3/2}(\log u)^6.
\]
Taking logarithms and dividing by $\log u$ proves Theorem~\ref{thm:spread}. In particular $\eta=o(\sigma)$ and the largest summand is $O_r(uF/n)=o(\sigma)$.

\section{From classes to points}
The centred independent summands divided by $\sigma$ have total variance one and uniformly vanishing absolute size. The Lindeberg condition holds, hence $(X-\mu)/\sigma$ converges in law to a standard normal. For a moving cutoff tending to $z$, bound the distribution between its values at $z-\varepsilon$ and $z+\varepsilon$ for each fixed $\varepsilon>0$, then use continuity of $\Phi$.

Take for instance $h_n=\sigma/\ell$, using $\delta\le4/n$ and the variance lower bound. For any permitted widths the interval about $a=\mu+z\sigma$ lies in the lower half eventually, since $\sigma=o(\mu)$ and $\mu=o(1)$. Each tuple contributes $h_n/\delta+O(1)$ admissible points regardless of endpoint conventions, hence finitely many and, for large $n$, at least one. Every such point is attained if $D\le a-h_n/2-\eta$, and none is attained if $D>a+h_n/2$. Thus the proportion lies between the two distribution values of $X$ at these cutoffs up to $O(\delta/h_n)$. Both standardized cutoffs tend to $z$, proving Theorem~\ref{thm:edge}.

For $c>r/2$, eventually $W+\eta<cu^2/\ell$, so completion and reflection suffice. For $0<c\le r/2$ take a class maximizing $D$. It has a point in $[W-\delta,W)$, necessarily missed. Even at equality the excess $ru\log u/\ell+O_r(B)$ over the proposed margin dominates $\delta$. Thus this point is inside the interval for every sufficiently large $n$, proving Theorem~\ref{thm:threshold}.

On a class $t$ with reflected class $t'$ all attained points lie between $D(t)$ and $A-D(t')$. After trimming $\eta$ from both ends, every point of $t$ in the remaining interval is attained by completion up to the midpoint and reflection above it. The intervals are nonempty eventually since $W+\eta=o(1)$. In each interval the number of points of $t$ differs from its length divided by $\delta$ by at most one. Summing over classes and dividing by $K$ gives an absolute error at most $2\eta+\delta$ from $A-2\mu$, as reflection permutes the classes. Since $(\log u)^{12}=o(u^{1/4})$, this proves Theorem~\ref{thm:count}. Subtracting one from each digit at $r=2$ proves Corollary~\ref{cor:signed} and hence Corollary~\ref{cor:transfer}, preserving interval counts and shifting the two endpoints by $-H_n$.

\section{Scope and reproducibility}
The audit records 8 of 8 main claims exact in Lean. All 9 of 9 compared statements are exact. The ninth combines the first six, with existence of widths in the individual density theorem. The formal proof supplies its own short cover, prime estimates and bounded summand limit theorem. The numerical illustration is separate. One limitation concerns the location of the edge. There is no explicit starting height, and the two-term estimate for $\mu$ has too large an error to locate a window on the scale $\sigma$.

\section{Data availability and use of AI}
The accompanying files give the proofs and the integer enumeration. AI systems assisted with the mathematics, formalization and writing. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Harmonic\penalty1000{}Digit\penalty1000{}Sums\penalty1000{}Gaussian\penalty1000{}Edge\penalty1000{}And\penalty1000{}Threshold} ($609$ audited declarations in the sealed snapshot, plus $34$ generated lemmas) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 8/8 exact (automated check only). Witnesses (HarmonicDigitSumsGaussianEdgeAndThreshold/axioms.out): 6 of 6 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($24$ definitions, $8$ theorem signatures), $6$ of $6$ selected binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/harmonic-digit-sums-gaussian-edge-and-threshold}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:cost}: Cost of a residue tuple & Lean Kernel & \texttt{Harmonic\penalty1000{}Digit\penalty1000{}Sums\penalty1000{}Gaussian\penalty1000{}Edge\penalty1000{}And\penalty1000{}Threshold.\allowbreak{}mu\_\allowbreak{}asymptotic} \\
Theorem~\ref{thm:max}: Largest cost & Lean Kernel & \texttt{Harmonic\penalty1000{}Digit\penalty1000{}Sums\penalty1000{}Gaussian\penalty1000{}Edge\penalty1000{}And\penalty1000{}Threshold.\allowbreak{}W\_\allowbreak{}asymptotic} \\
Theorem~\ref{thm:spread}: Spread & Lean Kernel & \texttt{Harmonic\penalty1000{}Digit\penalty1000{}Sums\penalty1000{}Gaussian\penalty1000{}Edge\penalty1000{}And\penalty1000{}Threshold.\allowbreak{}sigma\_\allowbreak{}asymptotic} \\
Theorem~\ref{thm:edge}: Local density & Lean Kernel & \texttt{Harmonic\penalty1000{}Digit\penalty1000{}Sums\penalty1000{}Gaussian\penalty1000{}Edge\penalty1000{}And\penalty1000{}Threshold.\allowbreak{}gaussian\_\allowbreak{}edge} \\
Theorem~\ref{thm:threshold}: Coverage & Lean Kernel & \texttt{Harmonic\penalty1000{}Digit\penalty1000{}Sums\penalty1000{}Gaussian\penalty1000{}Edge\penalty1000{}And\penalty1000{}Threshold.\allowbreak{}threshold} \\
Theorem~\ref{thm:count}: Distinct values & Lean Kernel & \texttt{Harmonic\penalty1000{}Digit\penalty1000{}Sums\penalty1000{}Gaussian\penalty1000{}Edge\penalty1000{}And\penalty1000{}Threshold.\allowbreak{}count} \\
Corollary~\ref{cor:signed}: Signed sums & Lean Kernel & \texttt{Harmonic\penalty1000{}Digit\penalty1000{}Sums\penalty1000{}Gaussian\penalty1000{}Edge\penalty1000{}And\penalty1000{}Threshold.\allowbreak{}signed\penalty1000{}Sumset\_\allowbreak{}eq} \\
Corollary~\ref{cor:transfer}: Translation of the edge & Lean Kernel & \texttt{Harmonic\penalty1000{}Digit\penalty1000{}Sums\penalty1000{}Gaussian\penalty1000{}Edge\penalty1000{}And\penalty1000{}Threshold.\allowbreak{}signed\_\allowbreak{}transfer} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\end{document}